\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{graphicx,caption}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Entanglement borrowing with a returned charge reference in each laboratory},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Fopt}{F_d^{*}}
\newcommand{\Flu}{F_d^{\mathrm{LU}}}
\newcommand{\Frel}{F_d^{\mathrm{rel}}}
\newcommand{\EE}{\mathbb E}
\newcommand{\id}{\mathbb I}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\ve}{\varepsilon}
\allowdisplaybreaks[2]
\title{Entanglement borrowing with a returned charge reference in each laboratory}
\author{Mark Gladden - Astra 6.2\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How large a neutral entangled pair can two laboratories borrow from a specified pure state while conserving local charge and returning both references and the source? For an unequal bipartition at fixed non-half filling, we determine the optimal root fidelity in a sector-flat binomial-rank model and transfer it to typical pure states in the corresponding fixed-charge Haar ensemble. With two independent pure Gaussian references, a common rank transport attains the product of a Gaussian translation cost and a periodic factor averaged over the curvature of the ranks. Broadening the references need not remove this second loss. When the combined reference variance diverges more slowly than the source variance, we determine the leading fixed-error yield. At equal variances, uniform references instead give a different resonant fidelity curve. Bounded reference variance limits the yield independently of source size for sector-flat sources with increasing ranks whose successive ratios are uniformly bounded. Finally, a charge-invariant mixed reference gives no improvement if its purification must return, although returning the joint physical state can permit fidelity tending to one. A dynamical application requires spectral control on individual trajectories, not just a law for charge variance.
\end{abstract}

\section{Introduction}

A fixed charge need not mean a small entanglement entropy. Consider a pure bipartite state with equal Schmidt probabilities inside each charge sector. Give the two parties neutral blank registers. Even if the occupied sectors are immense and their charge distribution is broad, the best charge-preserving product unitary has overlap exactly $1/\sqrt{2}$ with the state returned together with a Bell pair. The identity operation already does this well. The parties can do better if each possesses a local charge reference. A charge translation, however, leaves a record in the reference. We ask what it costs to return \emph{both} records as well as the source.

The cost involves two quite different pieces of information. A reference with Gaussian charge probabilities assigns a Gaussian fidelity to a charge translation. Separately, the rank of a charge block at fixed filling grows locally by a nonvanishing multiplicative factor. Rescaling a list of Schmidt coefficients can split a single block across two adjacent blocks, even when the reference is arbitrarily broad. The two effects can be distinguished quantitatively. Our main theorem (\S\ref{sec:nat}) computes both in a natural ensemble. The first step is to prove that one pair of physical local controls can attain an upper bound obtained by conditioning on laboratory charges. Optimizing a different pair for each choice of both charges would give the wrong answer in general.

The setting descends from entanglement embezzlement \cite{vdh}, the ordered-Schmidt formula for zero-communication transformations \cite{gc}, and entanglement under particle-number superselection \cite{svc}. Reference states that assist access to entanglement were studied in \cite{wvw}. Finite references can simulate transformations under conservation laws \cite{ref}, but implementation of a channel on arbitrary inputs differs from extracting a pair from a specified state and testing the global return. Covariant catalysis can depend on which systems' correlations are retained \cite{cov}. Periodic modular spectra already furnish obstructions to universal embezzlement \cite{per}. We do not claim a new variance resource, reference translation overlap, or periodicity obstruction. Here the problem is their interaction in an optimization over two compatible charge-preserving unitaries. Zhang, Liu and Chen \cite{zlc} examine a related hydrodynamic mechanism with different conversion operations. Our unconstrained comparison is with \emph{product unitaries}, not optimization under local operations and classical communication (LOCC).

We begin by constructing a single rank transport and determining when it is optimal. An exactly geometric tower isolates its lattice correction. Curvature of the multiplicities in the natural ensemble then averages this correction over the occupied charge packet. We give finite-apparatus converses, distinguish the role of reference shape and purification, and state precisely what additional control would turn the static result into a law along a dynamical trajectory. All transformations are state-specific. No gate-count bound, spatial locality assumption, or energy-constrained field-theory model is involved.

\section{The return test and a compatible transport}\label{sec:transport}

Write the source of integral total charge $Q$ in paired Schmidt bases:
\[
 |\psi\rangle=\sum_i\sqrt{p_i}\,|q_i,i\rangle_A|Q-q_i,i\rangle_B
              =\sum_q\sqrt{w_q}\,|\psi_q\rangle .
\]
The normalized Schmidt probability vector of $|\psi_q\rangle$ is $p^{(q)}$. Each laboratory has one reference and one neutral target register. Unless stated otherwise, the references are independent pure states with charge probabilities $a_r,b_s$. Choose basis vectors along the occupied pure amplitude in each charge space and absorb phases locally. Blank target registers start in $|00\rangle$; the desired target is $|\Phi_d\rangle=d^{-1/2}\sum_{\ell=0}^{d-1}|\ell\ell\rangle$. The overlap of the output with the \emph{entire} input source and both references tensored with $|\Phi_d\rangle$, maximized over product unitaries commuting with the respective laboratory charges, is $\Fopt$. For the finite constructions below, unoccupied charge levels needed for the stated translations are part of the specified laboratory. A shift on a one-sided reference by itself need not be unitary. Gaussian ladders may be truncated with errors tending to zero if the indicated translations remain available. Write $P(\rho,\sigma)=\sqrt{1-F(\rho,\sigma)^2}$ with $F$ the root fidelity. All logs are natural unless base two is indicated.

For a decreasing probability vector $p=(p_0,p_1,\ldots)$, define
\begin{equation}
 f_d(p)=\sum_{i\ge0}\sqrt{p_i p_{\lfloor i/d\rfloor}/d}.
 \label{eq:fd}
\end{equation}
Indeed, the target list repeats each input probability $d$ times at $1/d$ the weight. The singular-value trace inequality pairs the sorted Schmidt amplitudes; local Schmidt-basis alignment attains the bound \cite[Theorem 3]{gc}. Without references, each party's source charge identifies the same sector, so those alignments can be made independently and with common phase: $F^{\mathrm{no\,ref}}_d=\sum_qw_q f_d(p^{(q)})$. In a sector of rank $r$ with all entries $1/r$, \eqref{eq:fd} is $1/\sqrt d$ for every $r$.

With references, the unnormalized conditional probabilities at the joint totals $(x,y)$ are
\begin{equation}
 c_i(x,y)=p_i a_{x-q_i}b_{y-Q+q_i},\quad
 \eta_{xy}=\sum_i c_i(x,y),\quad p^{xy}_i=c_i(x,y)/\eta_{xy}.
 \label{eq:cond}
\end{equation}
At a given total, the buffer charge is determined by $i$. The target has the same total weights as the input. Dropping the requirement that Alice's unitary at $x$ be the same for every $y$ and conversely therefore gives
\begin{equation}
 \Fopt\le\Frel:=\sum_{xy:\,\eta_{xy}>0}\eta_{xy} f_d((p^{xy})^\downarrow).
 \label{eq:relax}
\end{equation}
For example, use $(|0,1\rangle+|1,0\rangle)/\sqrt2$, $a=(3/4,1/4)$, $b=(1/4,3/4)$, and $d=2$. Even unrestricted product unitaries give at most $1/\sqrt2$, attained by doing nothing. Yet $(x,y)=(1,1)$ has weight $5/16$ and list $(9/10,1/10)$, while all other sectors have rank one. Hence $\Frel=(11/16+ (5/16)(6/5))/\sqrt2=17/(16\sqrt2)$.

\begin{proposition}[A shared label map]\label{prop:map}
 Choose any common ordering of the source labels. Set $j=\lfloor i/d\rfloor$, $\ell=i-dj$ and $h_i=q_i-q_j$. With $B(a,h)=\sum_r\sqrt{a_r a_{r-h}}$, a single pair of allowed unitaries attains
 \begin{equation}
 F_{\mathrm{rank}}=\sum_i\sqrt{p_i p_j/d}\,B(a,h_i)B(b,h_i).
 \label{eq:map}
 \end{equation}
 Suppose a fixed source set of mass at least $1-\tau$ admits the same decreasing order of conditional probabilities, including zeros at the end, for joint totals of total mass at least $1-\epsilon_G$. Then
 $0\le\Frel-\Fopt\le 2\sqrt{\tau}+\epsilon_G$.
\end{proposition}
\begin{proof}
 At Alice send $(i,r,0)$ to $(j,r+h_i,\ell)$ and at Bob use $-h_i$. The charges are unchanged. The pair $(j,\ell)$ recovers $i$, after which the shifted charge recovers the input charge. Each local map thus completes to a basis permutation within every total-charge space, with no knowledge of the remote total. Contracting with the ideal output gives \eqref{eq:map}. For the order criterion, reindex just the retained set and apply that same construction. In a good sector it matches the two decreasing amplitude lists for the unnormalized restriction. Nonnegative permutation completions cannot subtract this contribution. Let $u$ be the sector amplitude vector and $v$ its restriction, padded with zeros. The rearrangement inequality gives $\|u^\downarrow-v^\downarrow\|_2\le\|u-v\|_2=\sqrt{t_{xy}}$, where $t_{xy}$ is the omitted squared mass. Neutral-target replication preserves this norm difference. Applying Cauchy--Schwarz in each slot of the overlap bounds its change by $2\sqrt{\eta_{xy}t_{xy}}$. Summing costs at most $2\sqrt{\tau}$, and discarding the bad totals costs at most $\epsilon_G$.
\end{proof}

For sector-flat probabilities $p_i=w_q/r_q$, prefix ranks $R_q=\sum_{u\le q}r_u$ and intervals $I_q=[R_{q-1},R_q)$ give an exact compressed form for the charge ordering:
\begin{equation}
 F_{\mathrm{rank}}=\sum_{q,t}|I_q\cap d I_t|\,
 \sqrt{\frac{w_qw_t}{d r_qr_t}}\, B(a,q-t)B(b,q-t).
 \label{eq:interval}
\end{equation}
Interval lengths are integer counts. They do not require expanding even one Schmidt vector. We also use continuity. For any fixed allowed unitary the target contraction $M=\langle\Phi_d|U|00\rangle$ has norm at most one. Thus changing the pure source, or the combined source and pure references, from $\xi$ to $\zeta$ changes its absolute overlap by at most $\big\||\xi\rangle\langle\xi|-|\zeta\rangle\langle\zeta|\big\|_1=2P(\xi,\zeta)$. Taking suprema does not change this bound. In particular a projection dropping mass $\delta$ costs at most $2\sqrt\delta$ after normalization.

\section{Geometric ranks and the microscopic loss}\label{sec:tower}

Consider charge sectors of rank $r_q=b^q$, $b\ge2$ an integer, each maximally entangled internally. An input label in sector $q$ is a word of $q$ base-$b$ digits. At the resonant dimension $d=b^k$, move the last $k$ digits to the neutral registers. Shorten the two original words, translate the two reference charges by $k$ and $-k$, and complete the partial maps on the remaining states. For occupied $q\ge k$ with adequate padding, the output contains the ideal pair \emph{exactly}. The digit states factor as the same maximally entangled neutral pair in every occupied sector. The remaining superposition has its charge packet shifted by $k$, so its joint return overlap is $B(w,k)B(a,k)B(b_{\mathrm{ref}},k)$, where $b_{\mathrm{ref}}$ denotes Bob's charge distribution.

Let $g_{V,m}(q)=Z_V(m)^{-1}e^{-(q-m)^2/(2V)}$ denote a discrete Gaussian. Its width parameter $V$ agrees with its actual variance up to an exponentially small broad-ladder correction and any cutoff error. Completing the square gives
\[
 B(g_{V,m},k)=e^{-k^2/(8V)}\frac{Z_V(m+k/2)}{Z_V(m)},\qquad
 \frac{Z_V(m)}{\sqrt{2\pi V}}=1+2\sum_{n\ge1}e^{-2\pi^2V n^2}\cos(2\pi nm).
\]
The last identity is Poisson summation. It is uniform in the lattice phase of the centre.

\begin{proposition}[Resonant tower]\label{prop:tower}
 Give the source and the two references Gaussian weights with widths $V=c_0 n,V_A=c_A n,V_B=c_B n$ for fixed positive constants. Place cutoffs and physical boundaries at least $n^{3/4}$ from their centres and allow the translated charge levels. For $0\le k\le K\sqrt n$, $d=b^k$, and $v=(V^{-1}+V_A^{-1}+V_B^{-1})^{-1}$,
 \[
 \Fopt=e^{-k^2/(8v)}+O(e^{-c n^{1/4}}).
 \]
\end{proposition}
\begin{proof}
 The digit map and the Gaussian identity give the lower bound; truncation of a pure Gaussian at the stated distance costs $O(e^{-c\sqrt n})$. For the converse the conditional weights in \eqref{eq:cond} are Gaussian in $q$ with width $v$ and centres depending on the totals. Outside totals of mass $O(e^{-c n^{1/4}})$ these centres lie within $O(n^{5/8})$ of the source centre. Restrict around each to a window of radius $M\asymp n^{5/8}$, losing $O(e^{-c n^{1/4}})$ even after the square root in the continuity estimate. Per-entry log probabilities there decrease by $\log b+(q-m_{xy}+1/2)/v>0$ per charge. With lower retained charge $q_-$, the prefix rank is $(b^{q+1}-b^{q_-})/(b-1)$. Relative to $I_q$, $d I_{q-k}$ is translated by a missing prefix of length $(b^k-1)b^{q_-}/(b-1)$. For $q\ge q_-+k+M/2$ the unmatched fraction is $O(b^{-M/2})$. Below that threshold the source mass is exponentially small, since $k=o(M)$. Cauchy--Schwarz bounds the unmatched contribution by the square root of its mass. The sector overlap thus agrees with $B(g_{v,m_{xy}},k)$ to the stated accuracy. Average \eqref{eq:relax}; no independently chosen conditional control was used for the lower bound.
\end{proof}

Away from resonance there is a loss even if the macroscopic envelopes barely change. If $R_{q-1}/R_q\to e^{-\mu}$, a target dilation by $d$ carries a real charge displacement $h+\theta$, $h\in\ZZ$, $0\le\theta<1$. In units of $R_q$ the source interval is $[e^{-\mu},1]$ and the internal target boundary is $e^{-\mu(1-\theta)}$. Weight its two subintervals by their square-root coefficient ratios. Their combined local factor is
\begin{align}
 A_\mu(\theta)
 &=\frac{(1-e^{-\mu(1-\theta)})e^{-\mu\theta/2}
       +(e^{-\mu(1-\theta)}-e^{-\mu})e^{\mu(1-\theta)/2}}
       {1-e^{-\mu}}\notag\\
 &=\frac{\cosh(\mu(\theta-1/2)/2)}{\cosh(\mu/4)},\qquad
 A_\mu(\theta+1)=A_\mu(\theta). \label{eq:A}
\end{align}
The periodic extension is Lipschitz, including its cusps at integers. In the comparable-width tower, set $D=\log d/\log b=O(\sqrt V)$. In typical sectors the two adjacent shifts differ by one, which costs $o(1)$ in the broad Gaussian factors. The prefix and tail bounds just given apply to both intervals, and the common charge order on the joint typical windows gives Proposition~\ref{prop:map}. Thus $\Fopt=e^{-D^2/(8v)}A_{\log b}(D)+o(1)$. The exponentially small error in Proposition~\ref{prop:tower} is not asserted at noninteger $D$.

A useful comparison with no superselection restriction uses $n$ identical qubit pairs with Schmidt probabilities $(p,1-p)$, $p>1/2$. Charge weights are binomial, multiplicities are $\binom{n}{q}$, and their typical adjacent ratio tends to $p/(1-p)$. For fixed $d$, typical shifts are bounded, the binomial translation factor tends to one, and atypical charges have negligible mass. Equation~\eqref{eq:A} then gives $\Flu\to A_\mu(\log d/\mu)$, $\mu=\log(p/(1-p))$. At $p=4/5,d=2$ the limit is $2\sqrt2/3$, although the modular variance grows linearly with $n$. The ordered rank spectrum, not a variance alone, retains information about resonance.

\section{A fixed-charge ensemble with curved multiplicities}\label{sec:nat}

Split $L$ sites, each of charge $0$ or $1$, into $L_A=fL$ and $L_B=(1-f)L$ sites with a fixed $0<f<1/2$. Set the total occupation to $N=\nu L$, $0<\nu<1/2$. Integer roundings affect none of the limits. Define
\begin{align*}
 r_q&=\binom{L_A}{q},& s_q&=\binom{L_B}{N-q},&
 w_q&=\frac{r_qs_q}{\binom{L}{N}},\\
 m&=L_A\nu,& \chi&=\nu(1-\nu),&
 V&=\frac{L_A L_B}{L-1}\chi,\qquad
 \mu=\log\frac{1-\nu}{\nu}.
\end{align*}
The canonical source has weight $w_q$ and flat rank $r_q$ on typical sectors. At charges where the complementary sector has smaller dimension ($s_q<r_q$), truncate and normalize; the omitted mass is exponentially small for an unequal cut. Particle-hole reflection covers fixed $\nu>1/2$ with $|\mu|$. Half filling is not covered.

\begin{theorem}[Optimal returned-reference fidelity]\label{thm:nat}
 Give the canonical source independent pure discrete-Gaussian references with $V_A,V_B\to\infty$. Assume that tail truncations and the restriction to physically available translations give vanishing errors. For example, cut the Gaussian references at a growing number of their standard deviations and pad the laboratory ladders to include every translated charge of the retained rank map. Put
 \[
 V_R=(V_A^{-1}+V_B^{-1})^{-1},\qquad v=(V^{-1}+V_R^{-1})^{-1},
 \qquad D=\frac{\log d}{\mu},\qquad \kappa=\frac{D}{\sqrt V}.
 \]
 For $D=O(\sqrt v)$ the optimum satisfies
 \begin{align}
 \Fopt&=e^{-D^2/(8v)}G_{\mu,f}(\kappa,D)+o(1),\label{eq:main}\\
 G_{\mu,f}(\kappa,D)&=\int_{\RR}\phi(u)\,
 A_\mu\!\left(D+\frac{1-f}{\mu}\kappa u\right)\,du,\qquad
 \phi(u)=(2\pi)^{-1/2}e^{-u^2/2}.\label{eq:G}
 \end{align}
 The remainder is uniform in the microscopic phase and bounded $D/\sqrt v$ along the specified variance sequences; no common convergence rate is asserted over all possible growth rates. The same formula holds in probability for the pure state drawn uniformly in the fixed-charge subspace. The realizing controls can depend on that state.
\end{theorem}

Figure~\ref{fig:phase} separates the periodic loss from the Gaussian envelope. The finite controls in panel B use one physical rank transport, not a numerical search over all allowed unitaries.
\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/rank-phase.pdf}
\caption{Curvature smooths, but does not erase, the rank-lattice factor. A: the tower factor $A_\mu$ and its Gaussian phase average $G_{\mu,f}$ at fixed $\kappa=0.5$, $\mu=\log5$, $f=1/3$. B: six finite integer-rank matches at $L=61{,}440$, $f=1/3$, $\nu=1/6$ and $V_A=V_B=V$. Open circles show the evaluated transport overlap (using the leading Gaussian reference factors) divided by $e^{-D^2/(8v)}$; crosses show the prediction from \eqref{eq:G} on the same scale. The symbols nearly coincide. The six displacements are equally spaced on the axis for display; their labels are rounded.}
\label{fig:phase}
\end{figure}

\subsection{Comparable or broader references}

First suppose each ratio $V_i/V$ is bounded below away from zero. The source is concentrated on $|q-m|\le \sqrt L\log L$, and the buffer deviations divided by their respective widths' square roots are at most $\log L$ except on probability $o(1)$. For the implied typical totals $(x,y)$ and throughout the source window the adjacent log ratio of the per-entry weights from \eqref{eq:cond} is $-\mu+o(1)$. In fact $(w_{q+1}/r_{q+1})/(w_q/r_q)=s_{q+1}/s_q=(N-q)/(L_B-N+q+1)$. The reference log increments are $O((\log L)/\sqrt{V_i}+(\sqrt L\log L)/V_i)$. Thus within the retained window every conditional list is decreasing in the same charge order (ties within a block are harmless). For hard truncations this argument may be made first with the uncut Gaussian weights and then transferred using the global pure-state continuity estimate; it does not assume monotonicity across moving cutoff edges. Thus \eqref{eq:interval} on the retained window achieves \eqref{eq:relax} to $o(1)$. The lower tail discarded in defining the rank prefix is geometrically smaller than blocks in any fixed standardized central window, so replacing the truncated prefix by the full one gives the same limit.

It remains to evaluate the rank match. Set $S(q)=\log R_q$, and write $\mu(q)=\log((L_A-q)/q)$. On a fixed standardized central window a geometric tail expansion of the binomial coefficients gives
\[
 R_q=\frac{r_q}{1-e^{-\mu(q)}}(1+O(L^{-1})),\qquad
 S'(m)=\mu+O(L^{-1}),\quad S''(m)=-\frac1{f\chi L}+O(L^{-2}).
\]
The derivative notation refers to a smooth approximating expression, not to a continuous extension of the step function counting ranks. Use the log-gamma interpolation for $\log r_q$ and the correction $-\log(1-e^{-\mu(q)})$ to locate the endpoints. The latter term changes the slope by $O(1/L)$ and its curvature by $O(1/L^2)$. The expansion for the sum follows by factoring out $r_q$: the ratio $r_{q-j}/r_q=e^{-j\mu(q)}(1+O((j+j^2)/L))$ for bounded $j$, with an exponentially summable tail. The exact counts in \eqref{eq:interval} are never interpolated.

For $q=m+\sqrt V z$, locate the matching endpoint by $S(q)-S(q-h)=\log d$. Taylor expansion on bounded $z,\kappa$ gives
\begin{equation}
 h=D+\frac{1-f}{\mu}\left(\kappa z-\frac{\kappa^2}{2}\right)+o(1).
 \label{eq:curv}
\end{equation}
Indeed, the quadratic term of $S$ supplies $\{2(q-m)D-D^2\}/(2f\chi L\mu)$ to this displacement. Cubic derivatives of order $L^{-2}$ produce $o(1)$ on this scale. Within one charge block the neighboring shift choices differ by one. Writing $\theta=h-\lfloor h\rfloor$, the scaled domain block has endpoints $e^{-\mu}+o(1),1$, and the target boundary inside it is $e^{-\mu(1-\theta)}+o(1)$. The two local square-root rank factors are $e^{-\mu\theta/2}+o(1)$ and $e^{\mu(1-\theta)/2}+o(1)$, respectively, ordered as in \eqref{eq:A}. A boundary within $o(1)$ of an endpoint affects only an $o(1)$ fraction. Changing $h$ by one or by its bounded curvature correction does not affect the leading Gaussian reference costs. The common factor from both references is $e^{-D^2/(8V_R)}+o(1)$.

For the charge weights the hypergeometric local limit (or Stirling expansion of the three binomial coefficients) on bounded $z$ is $\sqrt V\,w_q=\phi(z)+o(1)$. In the product $\sqrt{w_q w_{q-h}}$ use $h=D+O(1)$. This gives the density $e^{-\kappa^2/8}\phi(z-\kappa/2)$ after multiplication by $\sqrt V$. In \eqref{eq:curv}, substituting $z=u+\kappa/2$ removes the constant term. Summation of \eqref{eq:interval} now gives \eqref{eq:main} and \eqref{eq:G}. The omitted tails contribute $o(1)$ on sending the standardized window to infinity, by Cauchy--Schwarz and hypergeometric concentration. All local approximations on a fixed such window are uniform over bounded $\kappa$ and all phases. The Lipschitz bound in \eqref{eq:A} ensures continuity even if the nominal split passes a charge endpoint.

\subsection{The narrower-reference converse}

Suppose next $V_R=o(V)$, $V_R\to\infty$, and $D\le K\sqrt{V_R}$. For bounded typical standardized source charge, \eqref{eq:curv} gives $h=D+o(1)$. The bound extends to $|q-m|\le T_0\sqrt V$ if $T_0\to\infty$ slowly enough that $T_0 D/\sqrt V\to0$. The charge overlap tends to one. Both physical references are broad compared with one charge unit. The compatible global charge order therefore achieves
\begin{equation}
 e^{-D^2/(8V_R)} A_\mu(D)+o(1).\label{eq:narrow}
\end{equation}
Here a common monotone order on the \emph{whole} source window for every joint total need not exist. The upper bound requires a different window for each conditional distribution.

Write $m_A,m_B$ for the two reference centres. At $(x,y)$ the product likelihood for $q$ is proportional to $e^{-(q-t)^2/(2V_R)}$ with
\[
 t=V_R\left(\frac{x-m_A}{V_A}+\frac{Q+m_B-y}{V_B}\right).
\]
Under the joint law, $t-q$ is a centred weighted sum of the two reference charges up to exponentially small lattice effects, with variance $V_R(1+o(1))$. Thus typical $t$ lies in $m\pm T_0\sqrt V$. Choose $T_0,T_1\to\infty$ so slowly that
\[
 T_0T_1\sqrt{V_R/V}=o(1),\quad T_1^2 V_R/V=o(1),\quad
 T_1/\sqrt{V_R}=o(1).
\]
On $|q-t|\le T_1\sqrt{V_R}$ the hypergeometric factor in the conditional charge law varies by $1+o(1)$: its log slope is $O(T_0/\sqrt V+T_1\sqrt{V_R}/V)$ and its log curvature $O(1/V)$. To bound the rest, log concavity bounds $w_q$ above by the exponential tangent at the central lattice site. Multiplying by the Gaussian likelihood gives a Gaussian majorant whose centre shifts by $O(T_0 V_R/\sqrt V)=o(\sqrt{V_R})$. The inner window supplies a matching lower bound on the normalization. Hence the posterior is $o(1)$ in total variation from the discrete Gaussian of width $V_R$ at $t$.

On this local window the conditional per-entry slope is $-\mu+O(T_0/\sqrt V+T_1/\sqrt{V_R})<0$ in the limit. Work away from the bottom few standard deviations of the retained rank prefix; their posterior mass can be made arbitrarily small. The missing geometric prefix is negligible in the central blocks. Over $D$ consecutive levels the rank-slope error alters the displacement by $O(D T_0/\sqrt V+D^2/V+D T_1\sqrt{V_R}/V)=o(1)$. The same two-interval calculation now applies to the \emph{sorted conditional} spectrum, with posterior Gaussian translation cost $e^{-D^2/(8V_R)}$. It bounds \eqref{eq:relax} from above by \eqref{eq:narrow}. The lower bound used a common physical protocol; the local sorting was used only as a converse.

For general growing widths take any subsequence on which $v/V$ converges in $[0,1]$. A positive limit reduces to the comparable-or-broader case. A zero limit gives the narrow case; $v/V_R\to1$, $\kappa\to0$, and $G_{\mu,f}(\kappa,D)-A_\mu(D)\to0$ uniformly in phase. These alternatives prove the canonical assertion of Theorem~\ref{thm:nat}.

\subsection{State-by-state transfer}

For a Haar pure state in the charge-$N$ subspace of dimension $\mathcal D=\binom LN$, the random sector weights $W_q$ are Dirichlet with parameters $r_qs_q$, and conditional on them the block states have the normalized bipartite pure-state Haar law in dimension $r_qs_q$. This follows by grouping independent complex Gaussian amplitudes by sector and normalizing. In a central sector $r_q\le s_q$, the Haar second moment gives $\EE\Tr\rho_q^2=(r_q+s_q)/(r_q s_q+1)$, by contracting the identity and swap terms of the second tensor moment. Consequently
\[
 \EE\|\rho_q-\id/r_q\|_1\le \sqrt{\frac{r_q^2-1}{r_qs_q+1}},\qquad
 \EE\sum_q |W_q-w_q|\le\sqrt{\frac{M-1}{\mathcal D+1}},
\]
where $M$ is the number of allowed charges; the latter inequality follows from the Dirichlet variances and Cauchy--Schwarz. Since $f<1/2$, Stirling's formula bounds $s_q/r_q$ below exponentially on a fixed-density neighborhood of $m$. Its complement has exponentially small hypergeometric mass. Summing the two estimates gives $\EE\|\rho_A-\bar\rho_A\|_1\le C e^{-cL}$ for the canonical reduced state up to exponential truncation error. This concentration mechanism is also used in \cite{zlc}.

In each complementary charge sector choose paired Schmidt bases. A charge-preserving alignment can achieve the affinity of the two lists of reduced eigenvalues as the pure-state overlap with a flat reference purification. The purified distance is at most the square root of the trace-norm discrepancy. By Markov's inequality and the dimension-independent continuity estimate in \S\ref{sec:transport}, the operational optima differ by an exponentially small quantity with probability tending to one exponentially. This completes Theorem~\ref{thm:nat}. It is not an assertion that one control works on all Haar samples.

\section{Choosing the target dimension}\label{sec:yield}

For fixed $\ve\in(0,1)$ define $E_\ve=\max\{\log_2d:\Fopt\ge\sqrt{1-\ve^2}\}$. The maximum is over integer dimensions, not over a continuously varying charge shift. Consider first $V_i/V\to\alpha_i\in(0,\infty]$ and write $S=1+\alpha_A^{-1}+\alpha_B^{-1}$. The Fourier coefficients of the periodic function \eqref{eq:A}, computed by integrating the two exponentials on $[0,1]$, are
\[
 c_n=\frac{\mu\tanh(\mu/4)}{(\mu/2)^2+(2\pi n)^2},\qquad n\in\ZZ.
\]
They are positive and absolutely summable. Thus, with $\gamma=(1-f)\kappa/\mu$,
\[
 G_{\mu,f}(\kappa,D)=c_0+2\sum_{n\ge1}c_n\cos(2\pi nD)e^{-2\pi^2 n^2\gamma^2}.
\]
In particular $G(\kappa,D)\le G(\kappa,0)$ and strong smearing gives $c_0=4\tanh(\mu/4)/\mu<1$. Averaging the phase does not undo the loss.

\begin{corollary}\label{cor:yield}
 In the comparable-or-broader case,
 \[
 E_\ve=\frac{\mu\sqrt V}{\log 2}\kappa_\ve+o(\sqrt V),\qquad
 e^{-S\kappa_\ve^2/8}G_{\mu,f}(\kappa_\ve,0)=\sqrt{1-\ve^2}.
 \]
 For fixed bias and fixed $\alpha_i$, taking $L\to\infty$ \emph{first} gives
 \[
 \kappa_\ve=\frac{\sqrt{\pi/2}}{(1-f)\tanh(\mu/4)}\,\ve^2+O(\ve^4),
 \qquad \ve\downarrow0.
 \]
 For all the variance regimes in Theorem~\ref{thm:nat},
 $\Fopt/\Flu=e^{-D^2/(8V_R)}+o(1)$ on the stated scale.
\end{corollary}
\begin{proof}
 The phase-maximized envelope is strictly decreasing from one to zero since the Fourier coefficients are positive. For growing target dimension, choose an integer near $e^{\mu h}$ for an integer $h$ within $O(1)$ of the desired $D$. This attains phase $o(1)$ at $O(1)$ cost in log dimension. To exclude much larger $d$, extend the decreasing Schmidt list as $p(t)=p_{\lceil t\rceil-1}$ for $t>0$ (zero past its rank). The density $\rho(z)=e^zp(e^z)$ obeys the exact identity
 \begin{equation}
 f_d(p)=\int_{\RR}\sqrt{\rho(z)\rho(z-\log d)}\,dz.
 \label{eq:logrank}
 \end{equation}
 If a mass $1-\delta$ of $\rho$ lies in an interval shorter than $\log d$, that interval and its shift are disjoint, and splitting the integral gives $f_d(p)\le2\sqrt\delta$. In the natural spectrum, a central charge window of width $O(T\sqrt L)$ carries mass approaching one with $T$. Its central sorted log ranks span $O(T\sqrt L)$ by the positive finite slope $\mu$. To handle rare noncentral sectors first truncate them using the dimension-independent continuity estimate. The lowest prefix of the first retained rank block may extend to zero in the continuous rank coordinate; an $e^{-K}$ fraction has log rank more than $K$ below its top. Thus log rank centred near $\log R_m$ is tight on scale $\sqrt L$. For $\log d/\sqrt L\to\infty$ even $\Flu=o(1)$. The bounded-scale envelope therefore determines the optimum.

 Near integer phase $A_\mu(z)=1-(\mu/2)\tanh(\mu/4)|z|+O(z^2)$. Integration against the standard normal in \eqref{eq:G} and $\EE|U|=\sqrt{2/\pi}$ give
 $G_{\mu,f}(\kappa,0)=1-(1-f)\tanh(\mu/4)\kappa/\sqrt{2\pi}+O(\kappa^2)$. Equating to the return threshold proves the small-error expression. Finally, unrestricted pure product references do not change the Schmidt list. Its sorted overlap is given by the same central-block calculation without the two reference costs. The common factor $G$ is bounded below by $\operatorname{sech}(\mu/4)>0$ on this scale, so division gives the stated ratio.
\end{proof}
The ratio is not a penalty relative to unrestricted LOCC. For fixed target dimension even unrestricted product unitaries retain the factor $A_\mu(\log d/\mu)$ in the large ensemble.

\paragraph{Approaching half filling.} For $\mu_L=\log((1-\nu_L)/\nu_L)\downarrow0$ but $\mu_L\sqrt L\to\infty$ and positive finite comparable variance ratios, let $D_L/\sqrt V\to\kappa$ with $D_L=\log d/\mu_L$. The limiting fidelity is $e^{-S\kappa^2/8}$. To see this choose a growing window multiplier $T_L$ so slowly that $T_L/(\mu_L\sqrt L)\to0$. Conditional log-slope perturbations are $O(T_L/\sqrt L)=o(\mu_L)$ and the charge order holds. The tail of the rank prefix now has geometric decay length $O(1/\mu_L)=o(\sqrt L)$. On compact standardized windows the rank slope is $\mu_L+O(1/\sqrt L+1/(\mu_L L))$, so the displacement changes by $o(\sqrt L)$ and the Gaussian cost is unchanged. Fractional endpoint discrepancies contribute vanishing relative spectral contrast: over one block the local ratio tends to one, and $1-\operatorname{sech}(\mu_L/4)=O(\mu_L^2)$. Truncating outer windows as before proves the limit and the same Haar transfer applies. This argument does not include exactly half filling.

\section{Finite apparatus and shape-dependent plateaux}\label{sec:finite}

A growing but relatively narrow Gaussian apparatus has a sharp asymptotic law; a genuinely fixed apparatus calls for a nonasymptotic converse. To distinguish them, suppose $r_q$ is increasing with $r_{q+1}/r_q\le b$ on the occupied charge range, for a constant $b>1$, and put $S_b(W)=1+b+\cdots+b^W$.

\begin{proposition}[Single-laboratory cutoff]\label{prop:cut}
 For a charge-flat source, if either pure reference has support of span $W$ in charge units, $\Fopt\le\min\{1,\sqrt{S_b(W)/d}\}$. If one reference has actual standard deviation $\sigma$, then for every $R>0$,
 \[
 \Fopt\le \min\{1,\sqrt{S_b(\lceil2R\rceil)/d}\}+2\sigma/R.
 \]
\end{proposition}
\begin{proof}
 In a joint sector the support of the reference restricts $q$ to an interval of span at most $W$, regardless of the reference in the other laboratory. Its conditional rank $H$ is at most the sum of the occupied ranks, and its largest probability $p_{\max}$ is at most $1/r_{\min}$. Hence $H p_{\max}\le S_b(W)$. By \eqref{eq:fd} and Cauchy--Schwarz, $f_d(p)\le \sqrt{p_{\max}/d}\sum_i\sqrt{p_i}\le\sqrt{H p_{\max}/d}$. Average \eqref{eq:relax}. For finite variance, truncate to charges within $R$ of the mean, use Chebyshev's omitted-mass bound $\sigma^2/R^2$, and apply the pure-state continuity estimate.
\end{proof}
If one reference has a single charge then $\Fopt=d^{-1/2}$ exactly, by the identity lower bound. For $\sigma>0$ and demanded fidelity $f_0>0$, set $R=4\sigma/f_0$. This yields $d\le4S_b(\lceil8\sigma/f_0\rceil)/f_0^2$. Consequently the allowed log dimension is $O(1+\sigma)$ with constants independent of the source variance. In the natural ensemble first project to a fixed-density neighborhood of $m$ on which the ranks increase and the adjacent ratio $(L_A-q)/(q+1)$ is uniformly bounded above; the resulting fidelity error is exponentially small. Haar transfer supplies the analogous typical-state conclusion.

For $V_R\to\infty$ but $V_R/V\to0$, \eqref{eq:narrow} and the phase rounding in Corollary~\ref{cor:yield} now yield
\begin{equation}
 E_\ve=\frac{2\mu}{\log2}\sqrt{-\log(1-\ve^2)}\,\sqrt{V_R}+o(\sqrt{V_R}).
 \label{eq:plateau}
\end{equation}
There are no larger successful dimensions beyond the range $D=O(\sqrt{V_R})$: Proposition~\ref{prop:cut} at the narrower reference enforces this, since $\min(V_A,V_B)\le 2V_R$. Formula~\eqref{eq:plateau} does not solve the optimum when the apparatus stays fixed as the source grows.

\begin{theorem}[Uniform pure references]\label{thm:uniform}
 In the natural fixed-bias ensemble, replace the Gaussians by independent pure references with uniform charge probabilities on $M_A,M_B$ consecutive levels. Assume both lengths diverge with bounded ratio and $\max(M_A,M_B)=o(\sqrt V)$. For $D=k+o(1)$ with $k$ a nonnegative integer of order at most $\min(M_A,M_B)$,
 \[
 \Fopt=(1-k/M_A)_+(1-k/M_B)_++o(1),\qquad (x)_+=\max(x,0).
 \]
 The result also holds for an exactly geometric tower with a source packet locally flat over the reference scale on typical charge windows and supported away from its boundaries.
\end{theorem}
\begin{proof}
 On typical source charges the displacement in \eqref{eq:curv} is $k+o(1)$ and the charge packet changes by $o(1)$ over that shift. Equation~\eqref{eq:interval} thus achieves the product of the two uniform translation overlaps, with vanishing error. In a resonant tower the same bound follows from the fixed-digit operation. For the converse, conditioning on joint totals restricts the source to $n$ consecutive charge values, the intersection of two intervals. The source weight is asymptotically constant on each typical such interval: on $|q-m|\le T\sqrt V$ its log variation is $O(T\max_iM_i/\sqrt V+\max_i M_i^2/V)$, made $o(1)$ with slowly growing $T$. The conditional probability \emph{per charge} is therefore approximately uniform. Per Schmidt entry, however, it is proportional to the inverse rank: it decreases with charge and is not uniform.

 In a geometric interval with $n$ levels the conditional overlap at resonance equals $(n-k)_+/n+O_\mu(1/n)$. To see the error explicitly, index levels from zero. Their cumulative ranks are $(b^{q+1}-1)/(b-1)$. After dilation by $b^k$, the rank interval for level $q-k$ misses a prefix of $(b^k-1)/(b-1)$ sites relative to level $q$. For $q\ge k+C_\mu$, the relative mismatch is bounded by a geometric sequence in $q-k$, so its sum is $O_\mu(1)$. For $q<k+C_\mu$, the largest target amplitude bounds the overlap sum by $n^{-1}\sum_{q<k+C_\mu} b^{(q-k)/2}=O_\mu(1/n)$. Choose $C_\mu$ such that $b^{-C_\mu}/(b-1)<1/2$, valid also for $1<b<2$ in the limiting ratios. For the natural ranks, log multiplicities differ from a locally geometric progression by $o(1)$ over the intersection: the curvature cost is $O(\max_iM_i^2/L)$ and the deviation of the central slope times $\max_i M_i$ tends to zero on the same typical window. The scaled endpoints and square-root weights thus have relative errors $o(1)$, and the same conditional bound holds up to $o(1)$.

 Let $n_t$ be the intersection length associated with charge sum $t$ of the references. The average weight of this sum is exactly $n_t/(M_A M_B)$ before conditioning on individual laboratory totals; rare source values contribute $o(1)$ to the average. The identity
 \[
 \sum_t(n_t-k)_+=(M_A-k)_+(M_B-k)_+
 \]
 counts pairs of reference charges that remain in both intervals after opposite shifts of $k$. Summing the per-sector errors costs $O_\mu((M_A+M_B)/(M_AM_B))+o(1)$. The relaxation therefore matches the achieved overlap.
\end{proof}

For $M_A=M_B=M$, the combined variance is $(M^2-1)/24$. At $k/\sqrt{V_R}\to s$ the optimum tends to $(1-s/\sqrt{24})_+^2$ instead of $e^{-s^2/8}$. For $s=1$ these are $0.63342$ and $0.88250$. The individual triangular and Gaussian translation factors are familiar \cite{svc}. It is the matching operational upper bound that allows a comparison of \emph{optima}.

Figure~\ref{fig:shapes} compares the limiting curves with finite-reference controls for the uniform shape alone. For a finite tower packet with charge weights $w$, the digit-map overlap includes $B(w,k)$ as well as the two reference factors. The plotted translation values take $B(w,k)\to1$ first; the plotted sector bounds likewise use flat conditional charge weights.
\begin{figure}[tbp]
\centering\includegraphics[width=.95\linewidth]{figures/reference-shapes.pdf}
\caption{Equal variance does not imply equal return fidelity. Curves show the two limiting optima for equal reference variances, with diverging reference sizes much smaller than the source scale, on resonant (or asymptotically resonant) shifts. At $s=1$ the limits are $0.6334$ and $0.8825$. The five pairs of symbols use $M=512$ and an effectively flat, broad binary-tower source. Circles are translation values and plus signs are bounds from sorting the conditional spectra. These are finite-reference calculations in the broad-source limit, not bounds computed for a specified finite source packet.}
\label{fig:shapes}
\end{figure}

\paragraph{Finite interval check.} In an exact geometric interval ($b$ an integer), intersecting the actual integer endpoints gives, for $0<k<n$,
\[
 f_{b^k}=\frac{n-k}{n}
 +\frac{1-b^{-k/2}}{n(\sqrt b-1)}
 -\frac{(1-b^{-1/2})(b^k-1)}{n(b-1)}\sum_{q=k}^{n-1}b^{-q}.
\]
The first term counts complete matches above the threshold. The second sums the contribution below it by a geometric series. The final term discounts the unmatched prefix in each upper block. For $k\ge n$ all matches are to level zero, giving $b^{-k/2}(b^{n/2}-1)/(n(\sqrt b-1))$; for $k=0$ the overlap is one. These are conditional-spectrum identities, not exact finite-reference optima.

\section{What must return when the reference is mixed?}\label{sec:mixed}

Consider two independent mixed references $\rho_A,\rho_B$, each given a fixed purification $|\Gamma_i\rangle$ with inaccessible purifier $E_i$. In one test, denoted $F_{d,\mathrm{pur}}^*$, the purifiers are untouched and the ideal final pure state includes their \emph{original} joint states with the buffers. In the other, $F_{d,\mathrm{phys}}^*$, the final fidelity compares the joint physical state, including both named buffers, with the ideal source, both original density operators and the target. Only the purifiers are left out. This second test is stronger than checking separate one-body marginals.

\begin{theorem}[An invariant buffer with its purifier]\label{thm:pur}
 If either reference commutes with its charge,
 \[
 F_{d,\mathrm{pur}}^*=\sum_q w_q f_d(p^{(q)}).
 \]
 For any one reference $\rho$, writing $\Delta\rho$ for its dephasing between charge eigenspaces, the right-hand side plus $2P(\rho,\Delta\rho)$ is an upper bound for $F_{d,\mathrm{pur}}^*$ without the invariance assumption.
\end{theorem}
\begin{proof}
 Contract the laboratory unitary $U_A$ with its reference and purifier on input and output:
 $C_A=\langle\Gamma_A|(U_A\otimes\id_{E_A})|\Gamma_A\rangle
 =\Tr_{R_A}[(\rho_A\otimes\id)U_A]$, with the factors placed according to their laboratory spaces. This is a contraction on the source and target. If $\rho_A$ commutes with its charge, conjugating by charge rotations inside the partial trace shows $C_A$ commutes with the source charge, since $U_A$ conserves the total local charge and the target is neutral. Bob's analogous operator is a contraction irrespective of his reference coherence. The amplitude becomes $\langle\psi,\Phi_d|C_A\otimes C_B|\psi,00\rangle$. Alice's block diagonality pairs only equal source charges. In any such sector, the compression of Bob's operator also has norm at most one. Multiplication of a coefficient matrix on either side by a contraction cannot increase any of its ordered singular values. The singular-value trace inequality thus bounds the sector amplitude by $f_d(p^{(q)})$. Summing with $w_q$ proves the upper bound. Ignoring the two references and using the charge-block Schmidt alignments of \S\ref{sec:transport} attains equality with common phase.

 For the robust bound, choose purifications of $\rho$ and $\Delta\rho$ attaining their root fidelity. The choice of a purification does not affect this test, as an isometry on an untouched system leaves both the achieved and ideal overlaps unchanged. The global pure inputs differ in purified distance by $P(\rho,\Delta\rho)$. Apply the continuity estimate and then the invariant case.
\end{proof}

For a concrete separation take a binary tower with uniform source charge packet on $m$ consecutive levels above charge zero and two charge-diagonal physical buffers uniform on $M$ consecutive values. Allow empty levels for translation. A one-digit shift at both parties gives an \emph{exact} neutral Bell pair together with a translated pure source and translated physical buffers, in product with one another. Multiplicativity of fidelity and the commutativity of the two compared density operators within each buffer give
\[
 F_{2,\mathrm{phys}}^*\ge(1-1/m)(1-1/M)^2,\qquad
 F_{2,\mathrm{pur}}^*=1/\sqrt2 .
\]
At $m=128,M=256$ the achieved physical-return overlap is $0.984451$, while the other optimum is $0.707107$. Both density operators have zero charge quantum Fisher information; the difference is entirely in the tested return. More generally, a fixed resonant digit shift of $k$ has achieved physical-return overlap $B(w,k)B(a,k)B(b_{\mathrm{ref}},k)$ for diagonal reference distributions $a$ and $b_{\mathrm{ref}}$. Variable shifts can reveal the source label and decohere the physical output. No variable-shift mixed-state optimality follows.

Figure~\ref{fig:returns} contrasts the two return tests on the same input family.
\begin{figure}[tbp]
\centering\includegraphics[width=.95\linewidth]{figures/physical-or-purified.pdf}
\caption{Returning the physical buffer is not returning its purification. For four uniform binary towers, the achieved one-digit physical-return overlap (filled circles) separates from the exact purifier-return optimum (open diamonds). Each source packet contains $m$ charge levels; each diagonal buffer has $M=2m$ levels, with padding for the translation. Vertical segments mark a certified separation, not an uncertainty interval.}
\label{fig:returns}
\end{figure}

\section{Narrow source packets and a conditional dynamical law}\label{sec:dyn}

Keep the binomial ranks $r_q=\binom{L_A}{q}$ but choose canonical flat-sector weights $g_{W,m}$ with $W\to\infty$, $W=o(L_A)$ and $m=\nu L_A$ at fixed bias. Here $W$ is a charge \emph{variance parameter}, not a standard deviation. If both Gaussian references grow, $v=(W^{-1}+V_R^{-1})^{-1}\to\infty$, and $D=O(\sqrt v)$, the resulting formula is
\begin{equation}
 \Fopt=e^{-D^2/(8v)}A_\mu(D)+o(1).
 \label{eq:dyn}
\end{equation}
Indeed, for a typical $q=m+\sqrt W z$ the curvature shift in the local displacement has scale $D\sqrt W/(\mu L_A\chi)$ and constant part $O(D^2/L_A)$, both vanishing under the hypotheses. The normal charge affinity gives $e^{-D^2/(8W)}$. For reference widths bounded below compared to $W$, common charge order on growing central windows gives the upper bound; for relatively narrow references, centre instead at the posterior mean as in \S\ref{sec:nat}. Here the product of Gaussian weights already has discrete-Gaussian form, so no hypergeometric replacement is needed. Both bounds retain the phase $A_\mu(D)$ for individual dimensions, although optimizing phase recovers the Gaussian envelope. This is a different limit from sending the bias to zero.

For an actual pure trajectory, denote its local blocks by $w_q(t)\rho_q(t)$ and set
\[
 e_{\mathrm{spec}}=\sum_q\left\|w_q(t)\rho_q(t)
                   -g_{W(t),m}(q)\id/r_q\right\|_1 ,
\]
including the discrepancy from any cutoffs. Charge-preserving Schmidt alignment and the continuity estimate give $|F_d^*(\mathrm{actual})-F_d^*(\mathrm{canonical})|\le2\sqrt{e_{\mathrm{spec}}}$ for all $d$. In particular, \emph{if} this discrepancy vanishes along the trajectory, $W(t)=A\sqrt t(1+o(1))$ with $A>0$, $W(t)=o(L_A)$, and the preceding growing-width hypotheses apply, then
\[
 E_\ve(t)=\frac{2\mu}{\log2}\sqrt{-\log(1-\ve^2)}
 \sqrt{\frac{A\sqrt t\, V_R}{A\sqrt t+V_R}}+o(\sqrt{v(t)}).
\]
For the yield, round to resonant dimensions and bracket the strictly decreasing phase envelope at the fixed threshold; larger scales are excluded by log-rank concentration when $W$ is the bottleneck and by Proposition~\ref{prop:cut} when a reference is. Uniform-in-$d$ continuity preserves this bracketing. For a reference size chosen independently of time, the two terms in the effective inverse variance are comparable near $t_*=(V_R/A)^2$, provided that this time lies in the assumed trajectory regime. This is a crossover scale for a family of large references, not an asymptotic theorem at fixed finite $V_R$. Average diffusive variance and static Haar typicality do not establish the required trace-norm approximation for a local random circuit.

\section{Finite-spectrum checks and limitations}

The integer intervals in \eqref{eq:interval} give a direct check on the asymptotic calculation. For $L=61{,}440$, $f=1/3$, $\nu=1/6$, $D=44$, $V_A=V_B=V$, the rank overlap is $0.648013275$, compared with $0.648013753$ from \eqref{eq:main} and $0.681918363$ with $G$ omitted. The comparison uses truncated charge tails, floating-point probabilities and the leading Gaussian translation factor for each reference. It does not sum the discrete-Gaussian normalizer ratio in \S\ref{sec:tower}. The rank counts are exact integers, but the reported fidelities are not interval-certified. The Gaussian translation cost can be accurate while the rank matching still matters.

Table~\ref{tab:checks} summarizes four comparisons. The first two rows use $L=960$ and $245{,}760$; the last two use reference lengths $32$ and $512$.
\par\medskip\noindent\begin{minipage}{\linewidth}
\captionsetup{type=table}\caption{Finite checks: largest reported discrepancies within each stated comparison.}\label{tab:checks}
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
Comparison & Smaller size & Larger size\\
\midrule
Sorted minus charge-order conditional overlap (maximum) & $6.32\times10^{-4}$ & $1.55\times10^{-15}$\\
Full formula \eqref{eq:main}, narrow references (maximum error) & $0.006263$ & $0.001140$\\
Uniform references, base 2 (maximum comparison gap) & $0.09039$ & $0.00648$\\
Uniform references, base 5 (maximum comparison gap) & $0.03373$ & $0.00224$\\
\bottomrule
\end{tabular}
\end{minipage}\par\medskip
The sorting line evaluates the Gaussian likelihood at selected real-valued pairs $(x,y)$, without rounding them to physical charge totals. It tests the ordering calculation, not an average over the discrete output distribution. At the largest tested $L$ the reference-limited approximation \eqref{eq:narrow} itself can still differ by $0.05663$, in contrast to the full corrected expression. Explicit finite permutations in both laboratories reproduce \eqref{eq:map} in thirty tests to absolute error below $1.2\times10^{-16}$. The finite geometric interval formula agrees with integer rank matching in 108 checks to within $1.8\times10^{-15}$. These tests check calculations and rounding, not global unitary optimality.

Spectral comparisons outside the theorem help delimit the mechanism. Equation~\eqref{eq:logrank} implies the familiar Gaussian translation law if the normalized log-rank densities converge \emph{in $L^1$} after rescaling. A weak central limit theorem is insufficient, as the qubit example illustrates. For an oscillator character with partition multiplicities and Boltzmann factor $e^{-0.0125 n}$, matching a neutral Bell target in the truncated spectrum gives $0.99976771$ (Gaussian prediction $0.99977140$). For a half-filled XX interval of 1,024 sites, retaining the leading two million product eigenvalues gives $F_2\simeq0.9673963$. The reported $8\operatorname{Var}(-\log p)(1-F_2)/(\log 2)^2$ is approximately $1.5445$, not unity. Here the overlap uses the retained sorted terms, whereas the variance is computed from the one-body modes. These are finite numerical comparisons, not an infinite-tail error proof or an extrapolation to all critical chains \cite{cal}. In particular, a fixed-target second-order coefficient does not follow from a macroscopic Gaussian limit without local translation control.

For several commuting charges, a jointly Gaussian classical model with $K=h^\top Q+\xi$, independent residual $\xi$, source covariance $\Sigma$ and independent reference covariances $\Sigma_A,\Sigma_B$ would give conditional variance $\operatorname{Var}\xi+h^\top(\Sigma^{-1}+\Sigma_A^{-1}+\Sigma_B^{-1})^{-1}h$ for nonsingular covariances. This is a Gaussian conditioning identity, not a multicharge law for optimal borrowing. Conditional Schmidt probabilities contain the reference log weights as well. No general formula for arbitrary spectra, arbitrary targets, optimal reference shape at fixed variance, mixed-reference physical-return optima, non-Abelian symmetries or efficiently implementable controls is proved here. Our comparison with continuum or field-theoretic embezzlement concerns spectral structure, not a physical vacuum-energy extraction protocol.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed research and validation methods, and oversaw the work. OpenAI Astra 6.2 Ultra assisted with preparation of this manuscript and replay of finite computations. Gemini assisted with an independent manuscript review. No human proof verification or formalization is claimed.

\end{document}